\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\R}{\mathbb R}

\newcommand{\norm}[1]{\lVert#1\rVert}
\title{Sharp Finite Recognition of Smooth Weyl-Invariant Gravity Laws from Kerr Exteriors}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\quad \texttt{lintao\_mailbox@163.com}}
\date{January 2027}
\begin{document}
\maketitle
\begin{abstract}
We study the inverse problem of distinguishing the Einstein action from smooth local corrections $h(X,Y)$, where $X$ and $Y$ are the signed quadratic Weyl invariants. A regular Kerr exterior catalog covers the punctured invariant disk and fixes the correction to a linear Weyl-square plus Pontryagin term. A single matter-supported product contrast removes the former, leaving precisely the locally variationally redundant Pontryagin term. For a uniform $C^{1,\alpha}$ prior, calibrated scalar residuals with deterministic error $\delta$, and $n$ observations, the sharp quotient error is of order $\min\{1,(n+1)^{-\alpha(1+\alpha)/(1+2\alpha)}+\delta^{\alpha/(1+\alpha)}\}$. A graded radial and angular design attains this rate; exact smooth same-record perturbations give the lower bound even under deterministic adaptive sampling. This is recognition within a fixed local action class, not recovery from raw noisy metric data.
\end{abstract}

\section{The law-recognition problem}
Curvature invariants of Kerr have long been used to characterize the geometry and recover parameters \cite{AL}. The inverse problem here is different: a calibrated geometry and matter catalog is fixed, and the unknown object is the functional form of a curvature correction. Vacuum Einstein metrics are Bach-flat, as is familiar from conformal gravity \cite{LT,EH}; hence the mere availability of vacuum solutions cannot distinguish every higher-curvature term. We ask what can be recognized from a genuine signed invariant catalog and one additional matter record, and what finite scalar sampling costs.

Use oriented four-dimensional Lorentz metrics of signature $(-+++)$, fixed gravitational coupling $\kappa>0$, and calibrated units. The gravitational action is
\[
 S_g=(2\kappa)^{-1}\int\sqrt{|g|}\,[R+h(X,Y)],\quad
 X=C_{abcd}C^{abcd},\quad Y=({}^* C)_{abcd}C^{abcd}.
\]
The left dual uses a fixed orientation. The unknown $h$ is real and smooth on a neighborhood of $D=\{(X,Y):X^2+Y^2\le L^2\}$, with fixed $L>0$, a uniform $C^{1,\alpha}(D)$ cap, $0<\alpha\le1$, and strict smooth slack at $h=0$ in this norm. No uniform higher derivative or analyticity bound is imposed. The matter action is fixed throughout: $S_m=\int\sqrt{|g|}(-F_2^2/4-F_4^2/(2\cdot4!))$, with the ordinary contractions in the stated Lorentz signature. Both fields vanish on Kerr, and on a single fixed product they have the amplitudes derived below. The metric and matter fields are exact calibrated reference data, not newly generated forward solutions for each candidate action.

Define the correction tensor by compact inverse-metric variation
$\delta\int\sqrt{|g|}h=\int\sqrt{|g|}E_{ab}(h)\delta g^{ab}$.
The scalar observations are $T_h=\frac12 g^{ab}E_{ab}(h)$ at individual Kerr events and a specified mixed block difference $D_h$ at the product. Each row has deterministic absolute error at most $\delta\ge0$. A block difference is counted as one scalar (or two components, affecting constants only). The exact law criterion uses the full local field equations on the reference metrics; the quantitative criterion uses only these scalar rows. Neither asserts existence of a modified-law solution when its residual is nonzero.

For the target let
\[
 \norm{[h]}=\inf_{b\in\R}\sup_D |h(X,Y)-bY|.
\]
This is a quotient norm modulo the locally redundant Pontryagin term. No equivalence involving boundary charges, topology-sensitive actions or quantum effects is claimed. The minimax risk $E_n(\delta)$ is the infimum over deterministic algorithms using at most $n$ scalar rows, of their worst absolute quotient error; choices of rows may depend on previous observed values. For calibration, we also consider the radius of the fiber of laws admitted by the all-zero transcript in this norm.

\begin{theorem}\label{th:main}
A fixed subextremal Kerr spin ratio $a/M=9/10$ and exterior radius ratio $r/M=3/2$ suffice to cover every nonzero point of $D$ by varying latitude and positive mass. The exact full vacuum equations determine $h=a_0X+b_0Y$ on $D$, and both linear terms are genuine vacuum aliases. Adding one fixed positive matter-supported product of the form below leaves exactly $b_0Y$.
For continuum calibrated trace and one product contrast, the sharp risk is
$\asymp\min\{1,\delta^{\alpha/(1+\alpha)}\}$.
For every $n\ge1$,
\begin{equation}\label{eq:rate}
 E_n(\delta)\asymp
 \min\left\{1,(n+1)^{-\alpha(1+\alpha)/(1+2\alpha)}
       +\delta^{\alpha/(1+\alpha)}\right\}.
\end{equation}
The same order holds for the optimal zero-transcript radius. The upper bound uses predetermined rows; the finite lower bound includes arbitrary deterministic adaptive choices, repeated and arbitrarily clustered tags. Constants depend only on the fixed calibration and prior. If all accessible exterior spin magnitudes are bounded strictly below $\sqrt3/2$, the exact full equations on those exteriors and the same product admit nontrivial smooth aliases even at continuum resolution.
\end{theorem}

\section{Exact calibrated physical rows}
In the orientation of \cite{AL}, the actual Kerr invariant formula is
\begin{equation}\label{eq:kerr}
 X+iY=\frac{48 M^2}{(r+ia\cos\vartheta)^6}.
\end{equation}
The outer horizon is $r_+=M+\sqrt{M^2-a^2}$. At $a/M=9/10$, $r/M=3/2$ it satisfies $r_+/M=1+\sqrt{19}/10<3/2$. Given $X+iY=\rho e^{i\theta}$, $\rho>0$, $\theta\in[-\pi,\pi]$, choose
\[
 c=\cos\vartheta=-\frac53\tan(\theta/6),\qquad
 M=\left[\frac{48}{\rho((3/2)^2+(9c/10)^2)^3}\right]^{1/4}.
\]
Then $|c|<1$ and \eqref{eq:kerr} gives precisely the desired point. All these events are regular exterior events. For a bounded invariant disk the mass has a positive lower bound; the origin is only approached as $M\to\infty$ and need not itself be observed.

Under a local conformal change $g\mapsto e^{2\sigma}g$, the mixed Weyl tensor is invariant and $X,Y$ both have weight $-4$ (the two-form Hodge dual is conformally invariant in dimension four). The volume has weight $+4$. The compact variation $\delta g^{ab}=-2\sigma g^{ab}$ therefore gives exactly
\begin{equation}\label{eq:trace}
 T_h=Xh_X+Yh_Y-h,\qquad
 \frac{d}{d\rho}\frac{h(\rho e)}{\rho}
       =\frac{T_h(\rho e)}{\rho^2}
\end{equation}
for a unit vector $e\in\R^2$. There are no derivatives of the conformal test function. Complete vacuum compatibility implies $T_h=0$ on the punctured disk, so $h(0)=0$ by continuity and $h(\rho e)/\rho$ is independent of $\rho$. Differentiability at the origin yields $h(\rho e)=\rho\nabla h(0)\cdot e$. No analytic continuation is used.

Conversely for $h=a_0X+b_0Y$ the full correction vanishes on Kerr. The four-dimensional Euler density $G=R_{abcd}R^{abcd}-4R_{ab}R^{ab}+R^2$ satisfies
\[
 X=G+2R_{ab}R^{ab}-\tfrac23 R^2.
\]
The integral of $G$ has zero compact bulk variation by the Chern--Weil Euler identity, and the remaining quadratic Ricci terms have vanishing first variations on Ricci-flat metrics. Thus the Weyl-square term is genuinely an empirical vacuum alias, independently of observing only a trace. For $Y$, the Ricci parts in the Riemann decomposition contribute zero to the single-dual Pontryagin contraction by tracelessness and the algebraic Bianchi identity. Its density is proportional to $\mathrm{tr}(\Omega\wedge\Omega)$, with curvature two-form $\Omega$. Its variation is an exterior derivative $2d\,\mathrm{tr}(\delta\Gamma\wedge\Omega)$ by the covariant Bianchi identity. Hence $E_{ab}(Y)=0$ for arbitrary local metrics under compact variations.

For the matter observation take $dS_2(A)\times S^2(B)$ with positive sectional curvatures $A<B$, chosen so $X_*=R_*^2/3\in(0,L)$, where $R_*=2(A+B)$. On the product $R_{ab}R^{ab}=2(A^2+B^2)$ and $R_{abcd}R^{abcd}=4(A^2+B^2)$, giving $X=X_*,Y=0$. Take parallel Maxwell and four-form field strengths
\[
 F_2=\sqrt{2u}\,\operatorname{vol}_{S^2},\quad
 F_4=\sqrt{2v}\,\operatorname{vol}_{g},\quad
 u=\frac{B-A}{2\kappa},\quad v=\frac{A+B}{2\kappa}.
\]
They obey their local closed/co-closed field equations. Their mixed stress blocks are respectively $(-u,+u)$ and $(-v,-v)$ with these kinetic signs. Thus total stress $(-B,-A)/\kappa$ equals the Einstein tensor divided by $\kappa$. This is a real GR solution with the same matter action, not an arbitrarily assigned curvature row.

The invariants being constant on the product, the correction variation there is that of the constant-coefficient expression $h_X X+h_Y Y+(h-Xh_X-Yh_Y)$ evaluated at $(X_*,0)$. The constant term cancels in the block contrast and the Pontryagin variation vanishes. Parallel Ricci makes the integrated second Ricci variation terms vanish: the block of the Ricci-square variation is $2A^2-\frac12 R_{ab}R^{ab}$ on the Lorentz factor, with $B$ replacing $A$ on the sphere; for $R^2$ it is $2R_*A-R_*^2/2$ and similarly $B$. Hence
\begin{equation}\label{eq:anchor}
 D_h=E^S_S-E^L_L
 =\big[4(B^2-A^2)-\tfrac43 R_*(B-A)\big]h_X(X_*,0)
 =\tfrac23 R_*(B-A)h_X(X_*,0).
\end{equation}
Each block denotes a mixed component, not a block trace. Its known nonzero coefficient forces $a_0=0$ for $h=a_0X+b_0Y$. No extra record would suffice to exclude arbitrary $a_0$. Full exact joint equivalence is proved.

For the low-spin obstruction, if $|a|/M\le s<1$, the unreduced magnitude of the phase in \eqref{eq:kerr} is bounded above by $6\arctan(s/(1+\sqrt{1-s^2}))=3\arcsin s$. If $s<\sqrt3/2$, an open sector around the negative real axis is missing even with all exterior radii and masses. A nonzero small smooth bump supported strictly in this missing sector inside $D$ has vanishing jets near every observed invariant and near $(X_*,0)$. It therefore gives zero full correction equations on these references while not being a constant multiple of $Y$. At the equality spin threshold, boundary limits require separate treatment; the positive result above uses only strict regular exterior accessibility.

\section{Upper bound: graded rays and angular interpolation}
Write $h$ for the difference between two admissible laws compatible with the same noisy transcript. It has a fixed $C^{1,\alpha}$ cap; every observed residual has magnitude at most $2\delta$. Put $p=\nabla h(0)$. On a ray $f(t)=h(te)$, $T(t)=tf'(t)-f(t)$. On a panel $[a,a+\ell]$, $\ell\le a$, with sampled left endpoint,
\[
 T(t)-T(a)=t(f'(t)-f'(a))-\int_a^t(f'(u)-f'(a))\,du.
\]
Consequently $|T(t)|\le 2\delta+C a\ell^\alpha$. Keeping the factor $a$ is essential near the vertex. At the first sampled radius $r>0$, Taylor's estimate gives $|h(0)|\le2\delta+Cr^{1+\alpha}$ and
$|f(r)/r-p\cdot e|\le C(\delta/r+r^\alpha)$.
Integrating \eqref{eq:trace} through panels, including a partial final panel, yields
\begin{equation}\label{eq:ray}
 |f(\rho)/\rho-p\cdot e|
 \le C\left(\delta/r+r^\alpha+\sum\ell^{1+\alpha}/a\right),
 \qquad \rho\ge r .
\end{equation}
The noise uses the full integral of $t^{-2}$, not the number of panels. For $\rho<r$, Taylor gives absolute error $C(\delta+r^{1+\alpha})$.

Rescale fixed units if necessary. Let $N$ be the radial budget per angle and take \[r=\max(N^{-1},\delta^{1/(1+\alpha)}).\] If $r$ is not smaller than a fixed fraction of $\min(L,X_*)$, or $N$ is bounded, the desired estimate follows from the prior with a fixed adjusted constant. Otherwise divide $[r,L]$ into dyadic intervals with left endpoints $a_j=2^j r$ and last right endpoint $L$. Let $b=\alpha/(1+\alpha)$ and split interval $j$ into
\[m_j=\lceil c_\alpha N(a_j/L)^b\rceil\] equal panels with
$c_\alpha=(1-2^{-b})/4$.
Observe each left endpoint. The geometric sum and $O(\log N)$ ceiling overhead give $\sum_jm_j\le N$ for large $N$. Each panel length is at most $a_j$. The radial error satisfies
\[
 \sum\ell^{1+\alpha}/a
 \le C\sum_j a_j^\alpha m_j^{-\alpha}
 \le C N^{-\alpha}L^{b\alpha}\sum_j a_j^b
 \le C N^{-\alpha}.
\]
Thus $h(\rho e)-\rho p\cdot e$ on every chosen ray has absolute error $O(N^{-\alpha}+\delta^{\alpha/(1+\alpha)})$ uniformly, including the origin.

Choose $M_a$ equally spaced angles including zero. At every fixed radius, the function
\[h(\rho\cos\theta,\rho\sin\theta)-\rho p\cdot(\cos\theta,\sin\theta)\]
has uniform $C^{1,\alpha}$ norm in angle by the smooth parameterization and the prior. Linear interpolation between neighboring sampled rays gives error $O(M_a^{-(1+\alpha)})$: Taylor expansions about the interpolation point cancel the affine slope by the two barycentric weights, and the remainders are of that order. Periodicity handles the last interval. We interpolate the law residual itself, not the rough trace. Hence
\begin{equation}\label{eq:global}
 \sup_D|h-p_X X-p_Y Y|
 \le C\big(N^{-\alpha}+M_a^{-(1+\alpha)}
              +\delta^{\alpha/(1+\alpha)}\big).
\end{equation}
Observe also the Kerr trace at $(X_*,0)$ and the product contrast. Equations \eqref{eq:trace} and \eqref{eq:anchor} give $|h_X(X_*,0)|\le C\delta$ and $|h(X_*,0)|\le C\delta$. Inserting this point into \eqref{eq:global} controls $|p_X|$ by its right-hand side because $X_*>0$ is fixed. The $Y$ direction disappears in the quotient.

Allocate $M_a\asymp n^{\alpha/(1+2\alpha)}$ and $N\asymp n^{(1+\alpha)/(1+2\alpha)}$ with small fixed constants so $M_aN+O(1)\le n$. The two finite terms balance. Small $n$ and large noise are handled by the bounded prior. Any admissible law fitting the observed values exists at least because the true law does, and selecting one gives the uniform minimax upper by the pairwise diameter bound. This argument needs neither derivatives of noisy data nor stable inversion for the pointwise coefficients. For continuum observations use all angles and integrate directly starting at $r\asymp\delta^{1/(1+\alpha)}$ to obtain the stated continuum upper (or use the finite bounds as $n\to\infty$).

\section{Lower bound: true finite aliases and noise}
Follow any deterministic adaptive strategy along the exact Einstein zero transcript. There are at most $n$ Kerr scalar rows, including all repeated labels. Take a fixed angular arc near $\theta=\pi$, disjoint from the positive $X$ and $Y$ axes. Divide it into $M_a=\lceil(n+1)^{\alpha/(1+2\alpha)}\rceil$ equal half-open arcs of width $W\asymp M_a^{-1}$. Some arc contains at most $m\le n/M_a$ selected angles. Choose a smooth compactly supported angular function $\psi_W(\theta)=\psi((\theta-\theta_c)/W)$ on that arc, with $\psi(0)=1$, fixed smooth nonnegative $\psi$ supported strictly in $(-1/2,1/2)$.

Fix a macroscopic radial interval $[a,b]=[L/4,L/2]$. Sort its endpoints and the radial labels from the selected angular arc lying inside it, discarding repetitions. Set $\ell=(b-a)/(100(m+1))$. On each open gap $(u,v)$ define
$g(t)=\chi_+((t-u)/\ell)\chi_+((v-t)/\ell)$,
where the fixed smooth step $\chi_+$ is zero for nonpositive arguments and one for arguments at least one. Set $g=0$ on tags and outside $[a,b]$.
Then $0\le g\le1$, $\norm{g'}_\infty\le C/\ell$, and
$\int_a^b g\ge(b-a)-2(m+1)\ell\ge(b-a)/2$.
Tiny gaps give less integral but no derivative penalty. Define the normalized smooth primitive
$\Phi(t)=\int_{-\infty}^t g/\int_a^b g$.
It is zero before $a$, one after $b$, and $\Phi'$ vanishes at every corresponding radial query. Its Lipschitz norm is bounded and $[\Phi']_\alpha\le C\ell^{-\alpha}$ by interpolating sup and derivative bounds.

For a fixed small $c>0$ define
\begin{equation}\label{eq:alias}
 A_n=c\min(W^{1+\alpha},\ell^\alpha),\qquad
 h_n(\rho e(\theta))= A_n\rho\psi_W(\theta)\Phi(\rho).
\end{equation}
The function is zero near the origin and smooth on a neighborhood of the disk. Its trace is exactly $A_n\rho^2\psi_W\Phi'$, which vanishes at all selected Kerr labels by construction. Its jets vanish in a neighborhood of the positive-axis anchor so all product correction rows vanish too. Thus even adaptive data have precisely the same transcript under this law. This is an exact finite scalar alias, not an exact alternative full Kerr solution over the continuum.

The mixed angular and radial regularity must be checked for unequal scales. In polar orthonormal coordinates on the annulus $\rho\ge a/2$, the gradient components are
\[
 A_n\psi_W(\Phi+\rho\Phi'),\qquad
 A_n\psi_W'\Phi.
\]
Along a ray their $\alpha$-H\"older constants are bounded by
$C A_n(1+\ell^{-\alpha})$ and $CA_nW^{-1}$ respectively. At fixed radius they are bounded in angle by $C A_n W^{-\alpha}$ and $C A_n W^{-(1+\alpha)}$ respectively, since a smooth scaled first derivative has sup norm $O(W^{-1})$ and Lipschitz norm $O(W^{-2})$. Rotation of the basis costs $C A_n(1+W^{-1})$ in the same angular bound. Vary one coordinate at a time; on this annulus the shorter angle distance and radial change are bounded by fixed multiples of Euclidean separation. If one point has radius below $a/2$ and the other has nonzero gradient, their separation is at least $a/2$. Therefore
\[
 \norm{h_n}_{C^{1,\alpha}(D)}
 \le CA_n(1+\ell^{-\alpha}+W^{-(1+\alpha)}),
\]
so $c$ can ensure strict prior slack independently of any sampling gaps.

At radius $3L/4$ and angle $\theta_c$, $h_n=3LA_n/4$, while $h_n(0,L)=0$. For any real $b_0$, the sup discrepancy from $b_0Y$ is at least $|b_0|L$ and at least $3LA_n/4-|b_0|L$. Thus $\norm{[h_n]}\ge3LA_n/8$. Using $W\asymp M_a^{-1}$ and $\ell\gtrsim(1+n/M_a)^{-1}$ yields exactly the finite exponent in \eqref{eq:rate}. The triangle inequality gives half the separation as a worst-case estimation error on the identical transcript. This works even for an empty arc and is independent of the smallest tag spacing.

For the continuum noise lower, fix a smooth angular function $\psi_0$ equal to one on the negative real ray, supported in a sector away from the positive real axis. Let $\chi(u)$ be a fixed smooth function zero for $u\le1$ and one for $u\ge2$. Set
\[
 h_\varepsilon(\rho e(\theta))
    =c\varepsilon^\alpha\rho\psi_0(\theta)\chi(\rho/\varepsilon).
\]
The gradient has norm at most $C c\varepsilon^\alpha$ and the second derivative is at most $C c\varepsilon^{\alpha-1}$ wherever applicable (the homogeneous angular part is away from the origin). Combining the sup and Lipschitz gradient bounds gives uniform $C^{1,\alpha}$ slack for small $c$. Its trace is
$c\varepsilon^{\alpha-1}\rho^2\psi_0\chi'(\rho/\varepsilon)$, supported on the thin radial shell and bounded by $Cc\varepsilon^{1+\alpha}$, while the product correction is zero identically. At $(-L/2,0)$ the law magnitude is $c L\varepsilon^\alpha/2$ for small $\varepsilon$; no $bY$ can hide it. With $\varepsilon$ a suitably small fixed multiple of $\delta^{1/(1+\alpha)}$, every continuum row is compatible with Einstein zero data and the quotient distance is at least $c'\delta^{\alpha/(1+\alpha)}$. For larger noise fix any sufficiently small $\varepsilon>0$. Pairwise indistinguishability gives the same lower for all finite designs. The maximum of the two lower bounds is comparable to the clipped sum in \eqref{eq:rate}. The zero-transcript radius obeys the same bound. This proves Theorem~\ref{th:main}.

\section{Consequences and scope}
With $\alpha=1$, the exact finite risk is $n^{-2/3}$ rather than the $n^{-1}$ rate for ordinary two-dimensional $C^{1,1}$ value interpolation. More generally, to guarantee error $\eta\to0$ one needs and, up to fixed constants, suffices to use
\[
 n\gtrsim \eta^{-(1+2\alpha)/(\alpha(1+\alpha))},
 \qquad \delta\lesssim\eta^{(1+\alpha)/\alpha}.
\]
The reason is the anisotropic loss of one radial derivative in the measured quotient transport: angular interpolation retains order $1+\alpha$, while graded radial integration has order $\alpha$. The exact vacuum ambiguity in $X$ is qualitatively different from the universally locally redundant $Y$, while low-spin failure is a physical missing-sector obstruction. The results use actual calibrated signed invariants and a matter source satisfying the same equations. As opposed to forward parameter estimation from Kerr invariants \cite{AL} or selecting Einstein solutions with special boundary conditions in conformal gravity \cite{Maldacena,EH}, the theorem specifies what a smooth candidate law is forced to be by these particular reference equations and estimates the finite scalar consistency radius.

No conclusion is made for mixed Ricci--Weyl or higher derivative/nonlocal actions, bounded mass catalogs, arbitrary raw metric measurements, full noisy tensor records, uncalibrated matter, randomized menu improvements, experimental shot counts, global Pontryagin effects or universal derivation of general relativity. The proof is analytic; the separately retained exact symbolic and arithmetic checks are reproducibility diagnostics, not numerical inference of the theorem.

\paragraph{AI assistance and data.} ChatGPT extensively assisted derivation, checking and drafting under the author's direction. The results are analytic; separate mathematical checks and research records are retained by the author. No experimental data are required.

\end{document}